\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{array,longtable,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Zero-temperature and noisy-field magnetic-field chaos in XY gauge glasses for d <= 4},pdfauthor={Yan Ru Pei},pdfkeywords={XY gauge glass, magnetic-field chaos, spin glass, zero temperature, ground-state uniqueness, gauge symmetry, random field, Imry-Ma}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\one}{\mathbf 1}
\newcommand{\EF}{\E_{\mathrm F}}
\newcommand{\iso}{\mathrm{iso}}
\newcommand{\corr}{\mathrm{corr}}
\newcommand{\Haar}{\mathrm{Haar}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\argmin}{\operatorname*{arg\,min}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Zero-temperature and noisy-field magnetic-field chaos\\in XY gauge glasses for \(d\le 4\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Okuyama, Ohzeki and Nishimori proved that in the XY gauge glass on the \(d\)-dimensional torus, \(d\le 4\), the disorder average of the squared overlap between an equilibrium configuration at zero field and one in a fixed-direction field with Rayleigh-distributed amplitudes is bounded by a sequence \(\eps_L\to0\), at every pair of positive temperatures, and they left the zero-temperature case for future work. This note supplies it. For almost every disorder the ground state in the field is unique and the zero-field ground state is unique up to a global rotation, and the overlap of the field ground state with a zero-field equilibrium configuration, or with the zero-field ground state, obeys the same bound \(\eps_L\) at every system size. The bound holds for every gauge-covariant choice of the zero-field replica. The correlated bond law needed for the zero-temperature case is the law of the uniform bonds gauged by the zero-field ground state, and it is the weak limit of the finite-temperature correlated laws. The proofs combine the observation that the input bound is uniform in the temperature and the bonds, a Laplace principle at fixed system size, a short uniqueness argument for the zero-field ground state that rotates domains half-way, and a gauge identity for an arbitrary i.i.d.\ field law and an arbitrary gauge-covariant second replica. The same tools give field chaos in a uniform field \(he\) plus independent Gaussian noise \(sg_i\), \(s>0\), at all temperatures including zero, with constants that depend only on \(d\) and \(s\) and hence not on \(h\ge0\); more generally, at every positive temperature, for every i.i.d.\ field whose rotational average has a Gaussian convolution factor. In four dimensions the results inherit the condensed form in which the multiscale step of the input theorem is written.
\end{abstract}

\section{Introduction and main results}

\subsection{Background}

The XY gauge glass has energy \(-\sum_{b=(i,j)}\cos(\theta_i-\theta_j-A_b)\), with spin angles \(\theta_i\) and independent bond phases \(A_b\) uniform on the circle. Magnetic-field chaos is the statement that equilibrium configurations at zero field and at a nonzero field have vanishing mutual overlap in the thermodynamic limit. Okuyama, Ohzeki and Nishimori~\cite{oon} (OON below) proved such a statement on the \(d\)-dimensional torus with \(d\le4\), at every pair of positive temperatures, for a field in a fixed direction whose amplitudes are i.i.d.\ Rayleigh variables. Their proof has two parts. A gauge identity, of the type introduced for Ising spin glasses with correlated disorder~\cite{n24,n25}, equates the disorder-averaged overlap with the disorder-averaged squared magnetization of an XY model with correlated bonds in an isotropic Gaussian random field~\cite[Sec.~II A and Eq.~(43)]{oon}. The Imry--Ma mechanism~\cite{im}, in the rigorous form of Aizenman and Wehr~\cite{aw89,aw90} and the quantitative form of Dario, Harel and Peled~\cite{dhp} (DHP below), which OON extend to bond-dependent interactions, then bounds that magnetization for every fixed bond configuration~\cite[Theorem~1 and App.~A]{oon}.

OON point out that their bounds are uniform in the inverse temperature, and suggest that a zero-temperature version holds, obtained from their identity (43) by letting \(\beta\to\infty\) at fixed \(\beta_p\). They leave a careful treatment of this limit, and of the case in which both replicas are at zero temperature, which requires defining the limit \(\beta_p\to\infty\) of their correlated bond law, to future work~\cite[Sec.~III, p.~8]{oon}. This note supplies both cases and identifies the limiting correlated law. It also extends the result to fields that have an isotropic Gaussian component without being of OON's form, among them a uniform field plus independent Gaussian noise.

All results are corollaries of OON's Theorem~1(i) at positive temperature, obtained through limits taken at fixed system size. We do not use zero-temperature versions of the DHP estimates; OON note that they have not checked such versions for the present model~\cite[App.~A7, item (v), p.~14]{oon}.

\subsection{Setting}

Fix \(d\ge1\) and \(L\ge3\), and let \(\Lambda=\Lambda_L=(\Z/L\Z)^d\) be the discrete torus, \(N=L^d\). Only the torus is considered; OON note that fixed boundary conditions would change the gauge identities~\cite[p.~2]{oon}. Let \(\cE\) be the set of nearest-neighbour bonds of \(\Lambda\), each with a fixed orientation \(b=(i,j)\). (OON write \(A_{ji}=-A_{ij}\) instead; the conventions are equivalent.) Let \(\T=\R/2\pi\Z\), \(\Omega=\T^\Lambda\) and \(\cA=\T^\cE\), with normalized Haar measures \(\nu\) and \(\lambda\). For \(\theta\in\Omega\), \(A\in\cA\) and \(b=(i,j)\) put \(x_b(\theta,A)=\theta_i-\theta_j-A_b\) and \(\sigma(\theta_i)=(\cos\theta_i,\sin\theta_i)\in\R^2\). For a field configuration \(\eta\in(\R^2)^\Lambda\) and \(\beta\in(0,\infty)\) let
\begin{equation}\label{eq:H}
H(\theta;A,\eta)=-\sum_{b\in\cE}\cos x_b(\theta,A)-\sum_{i\in\Lambda}\eta_i\cdot\sigma(\theta_i),\qquad
\mu_\beta^{A,\eta}(\dd\theta)=\frac{e^{-\beta H(\theta;A,\eta)}\,\nu(\dd\theta)}{\int e^{-\beta H}\dd\nu}.
\end{equation}
The following special cases appear in OON.
\begin{itemize}[leftmargin=1.5em]
\item \emph{F-model.} \(\eta_i=hr_ie_1\) with \(h>0\), \(e_1=(1,0)\), and \(r=(r_i)\) i.i.d.\ with the Rayleigh density \(re^{-r^2/2}\) on \((0,\infty)\), independent of \(A\sim\lambda\). Then \(H_{\mathrm F}(\theta;A,r,h):=H(\theta;A,hre_1)=-\sum_b\cos x_b-h\sum_ir_i\cos\theta_i\), which is~\cite[Eq.~(7), p.~2]{oon}. We write \(\mu^{A,r}_{\beta,h}:=\mu_\beta^{A,hre_1}\) and \(\EF\) for the average over \((A,r)\).
\item \emph{Zero field.} \(H_0(\theta;A):=H(\theta;A,0)\) and \(\mu'^{A}_{\beta_p}:=\mu^{A,0}_{\beta_p}\).
\item \emph{Correlated model.} \(H(\theta;B,h\eta)\) with bonds \(B\in\cA\) and \(\eta=(\eta_i)\) i.i.d.\ standard Gaussian vectors in \(\R^2\); this is~\cite[Eq.~(8), p.~3]{oon} written in the variables of~\cite[Eq.~(2), p.~2]{oon}. \(\E_\eta\) denotes the average over \(\eta\).
\end{itemize}
The overlap and the magnetization are \(Q(\theta,\theta')=N^{-1}\sum_ie^{i(\theta_i-\theta'_i)}\) and \(M(\theta)=N^{-1}\sum_ie^{i\theta_i}\)~\cite[Eq.~(15)]{oon}; both have modulus at most \(1\). With \(\one=(1,\dots,1)\), we have \(Q(\theta,\theta'+\alpha\one)=e^{-i\alpha}Q(\theta,\theta')\) for \(\alpha\in\T\).

OON's Corollary~3~\cite[Eq.~(44), p.~7]{oon} states that, for \(d\le4\), \(h>0\) and \(\beta,\beta_p\in(0,\infty)\),
\begin{equation}\label{eq:aL}
a_L(\beta,\beta_p):=\EF\iint|Q(\theta,\theta')|^2\,\mu^{A,r}_{\beta,h}(\dd\theta)\,\mu'^{A}_{\beta_p}(\dd\theta')\longrightarrow0\qquad(L\to\infty).
\end{equation}
Throughout, \(\eps_L(d,h)\) denotes the sequence of OON's Theorem~1, restated as Theorem~\ref{thm:oon} below.

\subsection{Main results}

\begin{theorem}[Ground state in a field against zero-field equilibrium]\label{thm:A}
Let \(d\le4\), \(h>0\) and \(L\ge3\).
\begin{enumerate}[(a)]
\item For almost every \((A,r)\), \(H_{\mathrm F}(\cdot\,;A,r,h)\) has exactly one minimiser \(\theta^h=\theta^h(A,r)\) on \(\Omega\).
\item For every \(\beta_p\in(0,\infty)\),
\[
\EF\int|Q(\theta^h,\theta')|^2\,\mu'^{A}_{\beta_p}(\dd\theta')\le\eps_L(d,h).
\]
\end{enumerate}
In particular the left side of (b) tends to \(0\) as \(L\to\infty\), uniformly in \(\beta_p\).
\end{theorem}

\begin{theorem}[Both replicas at zero temperature]\label{thm:B}
Let \(d\le4\), \(h>0\) and \(L\ge3\). For \(\lambda\)-almost every \(A\), the minimisers of \(H_0(\cdot\,;A)\) form a single orbit \(\{\theta^0(A)+\alpha\one:\alpha\in\T\}\) of the global rotations, and
\[
\EF\,|Q(\theta^h,\theta^0)|^2\le\eps_L(d,h).
\]
The left side does not depend on the choice of \(\theta^0(A)\) in its orbit.
\end{theorem}

For the next statement let the gauge group \(\cG=\T^\Lambda\) act on bonds and spins by
\[
(\chi\cdot A)_b=A_b+\chi_i-\chi_j\quad(b=(i,j)),\qquad(\chi\cdot\theta)_i=\theta_i+\chi_i .
\]
\begin{definition}\label{def:cov}
A probability kernel \(\kappa\) from \(\cA\) to \(\Omega\) is \emph{gauge covariant} if \(\kappa(\chi\cdot A)=(\chi\cdot)_*\kappa(A)\) for all \(\chi\in\cG\) and \(A\in\cA\).
\end{definition}
Examples are \(\mu'_{\beta_p}\) for \(\beta_p\in(0,\infty)\), and the kernel \(\kappa_0\) that is, for almost every \(A\), the uniform (Haar) measure on the orbit of zero-field ground states (Lemma~\ref{lem:kappa0}). Covariant kernels are invariant under global rotations, since \(\chi=\alpha\one\) fixes every \(A\).

\begin{theorem}[Arbitrary gauge-covariant zero-field replica]\label{thm:Bp}
Let \(d\le4\), \(h>0\) and \(L\ge3\). For every gauge-covariant kernel \(\kappa\) and every \(\beta\in(0,\infty]\),
\[
\EF\iint|Q(\theta,\theta')|^2\,\mu^{A,r}_{\beta,h}(\dd\theta)\,\kappa(A;\dd\theta')\le\eps_L(d,h),
\qquad\text{where }\mu^{A,r}_{\infty,h}:=\delta_{\theta^h(A,r)} .
\]
\end{theorem}
With \(\kappa=\mu'_{\beta_p}\), Theorem~\ref{thm:Bp} is Lemma~\ref{lem:L1} for \(\beta<\infty\) (the bound behind~\eqref{eq:aL}, at fixed \(L\)) and Theorem~\ref{thm:A} for \(\beta=\infty\). With \(\kappa=\kappa_0\) it is Theorem~\ref{thm:B} for \(\beta=\infty\), and for \(\beta<\infty\) it bounds the overlap between the Gibbs measure in the field and the zero-field ground state.

\begin{proposition}[The zero-temperature correlated bond law]\label{prop:D}
Let \(d\ge1\) and \(L\ge3\). For \(\beta_p\in(0,\infty)\) let \(P^{(\beta_p)}_\corr\) be OON's correlated bond law~\cite[Eq.~(9) with \(\beta\) replaced by \(\beta_p\), p.~3]{oon}, that is, the probability measure on \(\cA\) with density \(e^{\beta_p\sum_b\cos B_b}/Z_0(B;\beta_p)\) with respect to \(\lambda\), where \(Z_0(B;\beta)=\int e^{-\beta H_0(\theta;B)}\nu(\dd\theta)\). As \(\beta_p\to\infty\), \(P^{(\beta_p)}_\corr\) converges weakly to the law \(P^{(\infty)}_\corr\) of
\[
B_b=A_b-\theta^0_i(A)+\theta^0_j(A)\qquad(b=(i,j)),\qquad A\sim\lambda,
\]
which does not depend on the choice of \(\theta^0(A)\) in its orbit. If \(d\le4\) and \(h>0\), then for every \(\beta\in(0,\infty)\)
\[
\int P^{(\infty)}_\corr(\dd B)\,\E_\eta\int|M|^2\dd\mu_\beta^{B,h\eta}\le\eps_L(d,h),
\]
and the left side equals the left side of Theorem~\ref{thm:Bp} with \(\kappa=\kappa_0\). Letting \(\beta\to\infty\) in the latter, on the side of the uncorrelated disorder as in the proof of Theorem~\ref{thm:A}, gives Theorem~\ref{thm:B} again.
\end{proposition}

\begin{theorem}[Uniform field plus Gaussian noise]\label{thm:C}
Let \(d\le4\), \(s>0\), \(h\ge0\), \(e\in\R^2\) with \(|e|=1\), and \(L\ge3\). Let \(A\sim\lambda\) and let \(g=(g_i)\) be i.i.d.\ \(N(0,I_2)\), independent of \(A\). Consider the field \(\eta_i=he+sg_i\), that is, \(H^{(s)}(\theta;A,g):=H(\theta;A,he+sg)\). Then for all \(\beta\in(0,\infty]\) and \(\beta_p\in(0,\infty]\),
\[
\E_{A,g}\iint|Q(\theta,\theta')|^2\,\mu_\beta^{A,he+sg}(\dd\theta)\,\mu'^{A}_{\beta_p}(\dd\theta')\le\eps_L(d,s).
\]
At \(\beta=\infty\) the first replica is the minimiser of \(H^{(s)}(\cdot\,;A,g)\), which is almost surely unique (Lemma~\ref{lem:Ug}); at \(\beta_p=\infty\) we set \(\mu'_\infty:=\kappa_0\). Here \(\eps_L(d,s)\) is the sequence that the proof of OON's Theorem~1~\cite[App.~A]{oon} produces at field strength \(s\): \(\eps_L(d,s)=CL^{-(4-d)/[4(8-d)]}\) for \(d\le3\), and for \(d=4\), \(\eps_L(d,s)=\min\{1,C/\sqrt{\ln\ln L}\}\) if \(L\ge16\) and \(\eps_L(d,s)=1\) if \(L<16\), with \(C=C(d,s)\). The bound is uniform in \(h\ge0\), \(e\), \(\beta\) and \(\beta_p\).
\end{theorem}

\begin{theorem}[Fields with a Gaussian component]\label{thm:Cp}
Let \(d\le4\) and \(L\ge3\). Let \(\rho\) be a Borel probability measure on \(\R^2\), let \(r_\alpha\) denote the rotation by \(\alpha\), and let \(\rho^\iso:=(2\pi)^{-1}\int_0^{2\pi}(r_\alpha)_*\rho\dd\alpha\) be the rotational average of \(\rho\). Assume that
\[
\rho^\iso=\rho_1*N(0,s^2I_2)\qquad\text{for some }s>0\text{ and some Borel probability measure }\rho_1 .
\]
Let \(\eta=(\eta_i)\) be i.i.d.\ with law \(\rho\), independent of \(A\sim\lambda\).
\begin{enumerate}[(i)]
\item For every \(\beta\in(0,\infty)\) and every gauge-covariant kernel \(\kappa\),
\[
\E_{A,\eta}\iint|Q(\theta,\theta')|^2\,\mu^{A,\eta}_\beta(\dd\theta)\,\kappa(A;\dd\theta')\le\eps_L(d,s).
\]
In particular this holds for \(\kappa=\mu'_{\beta_p}\) with \(\beta_p\in(0,\infty)\), and for \(\kappa=\kappa_0\), i.e.\ \(\beta_p=\infty\).
\item Assume in addition that for almost every \((A,\eta)\) the function \(H(\cdot\,;A,\eta)\) has exactly one minimiser \(\theta^{A,\eta}\). Then (i) also holds at \(\beta=\infty\), with \(\mu^{A,\eta}_\infty:=\delta_{\theta^{A,\eta}}\). This uniqueness holds if \(\rho=\rho_0*N(0,s^2I_2)\) for some Borel probability measure \(\rho_0\) (Lemma~\ref{lem:Ug}), and for OON's law \(\rho=\text{law of }hre_1\) with \(r\) Rayleigh (Lemma~\ref{lem:Uh}), for which \(\rho^\iso=N(0,h^2I_2)\).
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:main}
\begin{enumerate}[(a)]
\item \emph{Examples.} A Rayleigh amplitude times an independent uniform angle is a standard Gaussian vector~\cite[Eqs.~(2), (4)--(6), p.~2]{oon}, so OON's law has \(\rho^\iso=N(0,h^2I_2)\). Theorem~\ref{thm:Cp} with \(s=h\) and \(\rho_1=\delta_0\) therefore contains the bounds of Theorems~\ref{thm:A}--\ref{thm:Bp}. The law \(\rho=\delta_{he}*N(0,s^2I_2)\) gives Theorem~\ref{thm:C}. The isotropic Gaussian field \(\eta_i=sg_i\) has the same rotational average as OON's field at \(h=s\); by Proposition~\ref{prop:gauge} the two models have the same two-replica overlap statistics at every \(L\), every \(\beta<\infty\) and every gauge-covariant second replica. A strictly uniform field (\(\rho=\delta_{he}\), whose rotational average is uniform on the circle of radius \(h\)) has no Gaussian factor and is not covered (Section~\ref{sec:scope}).
\item \emph{Four dimensions.} OON's Appendix~A gives the key estimates of the four-dimensional multiscale argument and the treatment of general box sizes in condensed form, and refers to DHP~\cite{dhp} for further details of the covering construction, pointing to DHP's Eqs.~(8.52)--(8.64); see~\cite[p.~5 and App.~A7, item (iv), p.~14]{oon}. For \(d=4\), Theorems~\ref{thm:A}--\ref{thm:Bp} and the last part of Proposition~\ref{prop:D} rest on OON's Theorem~1(i) and inherit this. Theorems~\ref{thm:C} and~\ref{thm:Cp} rest on re-running OON's Section~A5 with a modified field (Section~\ref{sec:noisy} and Appendix~\ref{app:table}), and carry the same caveat for \(d=4\). For \(d\le3\), OON's Appendix~A is self-contained~\cite[p.~5]{oon}.
\item \emph{Mode of convergence.} All bounds hold at each fixed \(L\) for the disorder average of \(|Q|^2\); as in OON~\cite[p.~6]{oon}, no almost-sure statement as \(L\to\infty\) is made. Every temperature limit is taken at fixed \(L\), where the disorder law of the uncorrelated model does not depend on \(\beta\) or \(\beta_p\); no temperature limit is interchanged with \(L\to\infty\).
\item The first statement of Proposition~\ref{prop:D} holds in every dimension: it uses only Lemma~\ref{lem:U0}.
\end{enumerate}
\end{remark}

\subsection{Ideas of the proofs}

OON's Theorem~1(i) holds for every temperature and every bond configuration with the same \(\eps_L\); averaging it over the correlated bond law bounds \(a_L(\beta,\beta_p)\) at each \(L\), uniformly in both temperatures (Lemma~\ref{lem:L1}). At fixed \(L\) the Gibbs measures concentrate on the ground states as the temperature goes to zero (Lemma~\ref{lem:laplace}), so the zero-temperature bounds follow once ground states are almost surely unique. In a field this follows from an envelope argument: where the ground-state energy is differentiable in the disorder, all minimisers share the spin cosines and the bond sines (Lemmas~\ref{lem:Uh} and~\ref{lem:Ug}). At zero field all minimisers share the bond sines; two such minimisers differ by rigid rotations of domains, and rotating each domain half-way gives a third minimiser that contradicts the shared sines unless there is only one domain (Lemma~\ref{lem:U0}). Proposition~\ref{prop:gauge} generalises OON's identity (43) to every gauge-covariant second replica and every i.i.d.\ field law; the correlated side sees only the rotational average of the field law. For noisy fields, the Gaussian nature of the field enters OON's Appendix~A only through an integration by parts on box averages and a Gaussian measure estimate in four dimensions; an isotropic component is rotated along with the spins and never differentiated (Theorem~\ref{thm:corrframe} and Appendix~\ref{app:table}).

Section~\ref{sec:input} restates the input from OON. Section~\ref{sec:L1L2} proves the uniformity lemma and the Laplace principle, Section~\ref{sec:unique} the uniqueness lemmas, Section~\ref{sec:gauge} the gauge identity and Theorems~\ref{thm:A}--\ref{thm:Bp} and Proposition~\ref{prop:D}, and Section~\ref{sec:noisy} Theorems~\ref{thm:C} and~\ref{thm:Cp}. Section~\ref{sec:scope} lists what is not claimed. Appendix~\ref{app:table} records, step by step, where \(s>0\) enters the re-run of OON's Appendix~A.

\section{The input}\label{sec:input}

We restate the two results of OON that we use, in the notation of~\eqref{eq:H}.

\begin{theorem}[{\cite[Theorem~1(i), pp.~5--6]{oon}}]\label{thm:oon}
Let \(d\le4\) and \(h>0\). There is a sequence \(\eps_L=\eps_L(d,h)\), depending only on \(d\), \(h\) and \(L\), with \(\eps_L\to0\) as \(L\to\infty\), such that for every \(\beta\in(0,\infty)\) and every \(B\in\cA\),
\begin{equation}\label{eq:thm1}
\E_\eta\int|M(\theta)|^2\,\mu_\beta^{B,h\eta}(\dd\theta)\le\eps_L ,
\end{equation}
where \(\eta=(\eta_i)\) are i.i.d.\ standard Gaussian vectors in \(\R^2\). One can take \(\eps_L=CL^{-(4-d)/[4(8-d)]}\) for \(d\le3\), and for \(d=4\), \(\eps_L=\min\{1,C/\sqrt{\ln\ln L}\}\) if \(L\ge16\) and \(\eps_L=1\) if \(L<16\), with \(C\) depending only on \(d\) and \(h\).
\end{theorem}

Inequality~\eqref{eq:thm1} is OON's Eq.~(35), for their model (8) with fixed bonds \(B\) and periodic boundary conditions, with the thermal average at inverse temperature \(\beta\)~\cite[Eq.~(12), p.~3]{oon}. The rates are stated in the sentence following OON's Eq.~(36), p.~6. The feature we rely on is that one sequence serves all temperatures and bonds: in OON's words, the properties are ``valid for every inverse temperature \(\beta>0\) and every bond configuration''. We use only part~(i) of OON's Theorem~1, never part~(ii), which concerns boxes with boundary conditions.

For \(\beta\in(0,\infty)\) put \(w_\beta(B):=e^{\beta\sum_b\cos B_b}/Z_0(B;\beta)\). OON's Eq.~(11)~\cite[p.~3]{oon} states that \(\int w_\beta\dd\lambda=1\) for every \(\beta\), so that \(P^{(\beta)}_\corr=w_\beta\lambda\) is a probability measure. OON's identity (43)~\cite[Sec.~II D, p.~7]{oon}, with \(E^{(\beta_p)}_\corr\) defined by their Eq.~(14) with \(\beta\) replaced by \(\beta_p\)~\cite[p.~3]{oon}, reads in our notation as follows: for \(\beta,\beta_p\in(0,\infty)\), \(h>0\) and every bounded measurable function \(\psi\) on the closed unit disk~\cite[text before Eq.~(21), p.~4]{oon},
\begin{equation}\label{eq:43}
\EF\iint\psi(Q(\theta,\theta'))\,\mu^{A,r}_{\beta,h}(\dd\theta)\,\mu'^{A}_{\beta_p}(\dd\theta')
=\int\lambda(\dd B)\,w_{\beta_p}(B)\,\E_\eta\int\psi(M)\dd\mu_\beta^{B,h\eta}.
\end{equation}
OON's (43) also has a middle member, for the random-field model, which we do not need. Proposition~\ref{prop:gauge} below re-derives~\eqref{eq:43} and generalises it.

\section{Uniformity in temperature and the Laplace principle}\label{sec:L1L2}

\begin{lemma}\label{lem:L1}
Let \(d\le4\), \(h>0\) and \(L\ge3\). Then \(a_L(\beta,\beta_p)\le\eps_L(d,h)\) for all \(\beta,\beta_p\in(0,\infty)\).
\end{lemma}

\begin{proof}
By~\eqref{eq:43} with \(\psi(q)=|q|^2\), \(a_L(\beta,\beta_p)=\int\lambda(\dd B)\,w_{\beta_p}(B)\,\E_\eta\int|M|^2\dd\mu_\beta^{B,h\eta}\). By Theorem~\ref{thm:oon}, applied at inverse temperature \(\beta\) with the bonds \(B\), the inner average is at most \(\eps_L(d,h)\) for every \(B\). Since \(w_{\beta_p}\ge0\) and \(\int w_{\beta_p}\dd\lambda=1\), integrating gives the claim.
\end{proof}

OON state the consequence~\eqref{eq:aL} as a limit at fixed temperatures; Lemma~\ref{lem:L1} records that the same two facts give a bound at each \(L\), uniform in both temperatures. This uniformity is what allows temperature limits at fixed \(L\).

\begin{lemma}[Laplace principle]\label{lem:laplace}
Let \(X\) be a compact metric space, \(\nu\) a Borel probability measure on \(X\) with full support, \(H:X\to\R\) continuous, \(m=\min H\), \(K=\argmin H\), and \(\mu_\beta(\dd x)=e^{-\beta H(x)}\nu(\dd x)/Z_\beta\).
\begin{enumerate}[(i)]
\item Every weak limit point of \(\mu_\beta\) as \(\beta\to\infty\) is concentrated on \(K\).
\item If \(K=\{x^*\}\), then \(\mu_\beta\Rightarrow\delta_{x^*}\).
\item Let \(X=\Omega\) with \(\nu\) Haar measure, and let \(H\) be invariant under the global rotations \(R_\alpha\theta=\theta+\alpha\one\). If \(K=\{\theta^\circ+\alpha\one:\alpha\in\T\}\) is a single orbit, then \(\mu_\beta\Rightarrow\Haar_K\), the law of \(\theta^\circ+\alpha\one\) with \(\alpha\) uniform on \(\T\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let \(U\supseteq K\) be open. On the compact set \(X\setminus U\), \(H\ge m+2\delta\) for some \(\delta>0\). The set \(V=\{H<m+\delta\}\) is open and nonempty, so \(\nu(V)>0\). Hence \(\mu_\beta(X\setminus U)\le e^{-\beta(m+2\delta)}/(e^{-\beta(m+\delta)}\nu(V))=e^{-\beta\delta}/\nu(V)\to0\). Let \(\mu_\infty\) be the limit along \(\beta_n\to\infty\). For \(\epsilon>0\) the set \(W_\epsilon=\{x:\operatorname{dist}(x,K)>\epsilon\}\) is open and contained in \(X\setminus U_\epsilon\), where \(U_\epsilon=\{\operatorname{dist}(\cdot,K)<\epsilon\}\) is an open neighbourhood of \(K\). By the portmanteau theorem and the estimate just proved, \(\mu_\infty(W_\epsilon)\le\liminf_n\mu_{\beta_n}(W_\epsilon)\le\liminf_n\mu_{\beta_n}(X\setminus U_\epsilon)=0\). Letting \(\epsilon\downarrow0\), \(\mu_\infty(X\setminus K)=0\).

(ii) The space of probability measures on \(X\) is weakly compact, and by (i) its only possible limit point is \(\delta_{x^*}\).

(iii) \(R_\alpha\) preserves \(H\) and \(\nu\), so every \(\mu_\beta\), and hence every limit point \(\mu_\infty\), is \(R_\alpha\)-invariant. By (i), \(\mu_\infty\) is concentrated on \(K\). The map \(\alpha\mapsto\theta^\circ+\alpha\one\) is a homeomorphism from \(\T\) onto \(K\) (it is injective because \(\alpha\one=0\) in \(\T^\Lambda\) only for \(\alpha=0\)), and it intertwines \(R_\alpha\) with translation by \(\alpha\). Thus \(\mu_\infty\) pulls back to a translation-invariant probability measure \(\pi\) on \(\T\). Its Fourier coefficients satisfy \(\hat\pi(k)=e^{ik\alpha}\hat\pi(k)\) for all \(\alpha\), so \(\hat\pi(k)=0\) for \(k\ne0\) and \(\pi\) is uniform. Every limit point is therefore \(\Haar_K\), and compactness gives convergence.
\end{proof}

\section{Uniqueness of ground states}\label{sec:unique}

Functions on \(\cA=\T^\cE\) are identified with \(2\pi\)-periodic functions on \(\R^\cE\); \(\lambda\) is the image of the uniform law on \([0,2\pi)^\cE\), a product of absolutely continuous laws. A partial derivative of a function on \(\cA\) at \(A\) means the partial derivative of its periodic lift at a lift of \(A\). The minimum over \(\Omega\) of a function of \(\theta\) is denoted \(\min_\theta\).

\begin{lemma}[Envelope]\label{lem:env}
Let \(\Theta\) be a compact metric space, \(I\subseteq\R\) an open interval, and \(f:\Theta\times I\to\R\) continuous with \(f(\theta,\cdot)\) differentiable on \(I\) for each \(\theta\). Let \(E(t)=\min_\theta f(\theta,t)\). If \(E\) is differentiable at \(t_0\), then \(E'(t_0)=\partial_tf(\theta,t_0)\) for every minimiser \(\theta\) of \(f(\cdot,t_0)\).
\end{lemma}

\begin{proof}
For such \(\theta\) and small \(u\ne0\), \(E(t_0+u)-E(t_0)\le f(\theta,t_0+u)-f(\theta,t_0)\). Dividing by \(u>0\) and letting \(u\downarrow0\) gives \(E'(t_0)\le\partial_tf(\theta,t_0)\); dividing by \(u<0\) and letting \(u\uparrow0\) gives the reverse inequality.
\end{proof}

\begin{lemma}[Partial derivatives exist almost everywhere]\label{lem:ae}
Let \(X\) be a separable metric space, \(n\ge1\), \(c\ge0\), and \(E:X\times\R^n\to\R\) continuous. Assume that for every \((x,p)\) and every \(k\le n\) the function \(t\mapsto E(x,p+te_k)-ct^2/2\) is concave on \(\R\). Let \(D\) be the set of \((x,p)\) at which all partial derivatives \(\partial_{p_k}E(x,p)\), \(k=1,\dots,n\), exist. Then \(D\) is Borel, and \((m\otimes\pi)(D)=1\) for every Borel probability measure \(m\) on \(X\) and every product \(\pi=\pi_1\otimes\dots\otimes\pi_n\) of Borel probability measures on \(\R\) that are absolutely continuous with respect to Lebesgue measure.
\end{lemma}

\begin{proof}
Fix \(k\) and \((x,p)\), and let \(\varphi(t)=E(x,p+te_k)-ct^2/2\), a finite concave function on \(\R\). Its one-sided derivatives \(\varphi'_\pm(t)\) exist and are finite, and \(\varphi'_\pm(t)=\partial^\pm_{p_k}E(x,p+te_k)-ct\). The difference quotient \((\varphi(u)-\varphi(0))/u\) is nonincreasing in \(u\in\R\setminus\{0\}\), so
\[
\partial^+_{p_k}E(x,p)=\lim_{j\to\infty}j\,[E(x,p+e_k/j)-E(x,p)],\qquad
\partial^-_{p_k}E(x,p)=\lim_{j\to\infty}j\,[E(x,p)-E(x,p-e_k/j)],
\]
pointwise limits of continuous functions on \(X\times\R^n\) (the term \(ct^2/2\) does not affect these limits). Hence \(D_k:=\{\partial^+_{p_k}E=\partial^-_{p_k}E\}\) is Borel, and so is \(D=\bigcap_kD_k\). Concavity gives \(\varphi'_+(t)\le\varphi'_-(t)\) for all \(t\), and \(\varphi'_+(t)\ge(\varphi(t')-\varphi(t))/(t'-t)\ge\varphi'_-(t')\) for \(t<t'\). The open intervals \((\varphi'_+(t),\varphi'_-(t))\), \(t\in\R\), are therefore pairwise disjoint, so only countably many are nonempty. Thus, for each \(x\) and each choice of the coordinates \(p_l\), \(l\ne k\), the set \(\{p_k:(x,p)\notin D_k\}\) is countable and hence \(\pi_k\)-null. Tonelli's theorem gives \((m\otimes\pi)(X\times\R^n\setminus D_k)=0\), and the union over \(k\) is null.
\end{proof}

\begin{lemma}[Uniqueness in OON's field]\label{lem:Uh}
Let \(h>0\). For almost every \((A,r)\), \(H_{\mathrm F}(\cdot\,;A,r,h)\) has exactly one minimiser on \(\Omega\).
\end{lemma}

\begin{proof}
\(H_{\mathrm F}(\theta;A,r,h)=-\sum_b\cos x_b(\theta,A)-h\sum_ir_i\cos\theta_i\) makes sense for all \((A,r)\in\R^\cE\times\R^\Lambda\). Let \(E(A,r)=\min_\theta H_{\mathrm F}(\theta;A,r,h)\), a continuous function. For fixed \(\theta\), \(H_{\mathrm F}\) is affine in each \(r_i\), with \(\partial_{r_i}H_{\mathrm F}=-h\cos\theta_i\); and \(\partial_{A_b}H_{\mathrm F}=-\sin x_b(\theta,A)\), \(\partial^2_{A_b}H_{\mathrm F}=\cos x_b(\theta,A)\le1\). So for every coordinate \(t\) of \((A,r)\), \(t\mapsto H_{\mathrm F}-t^2/2\) is concave, and so is its minimum over \(\theta\). Lemma~\ref{lem:ae} (with \(X\) a point, \(n=|\cE|+|\Lambda|\), \(c=1\), \(\pi_k\) uniform on \([0,2\pi)\) for bond coordinates and Rayleigh for site coordinates) shows that for almost every \((A,r)\) all partial derivatives of \(E\) exist; also \(r_i>0\) for all \(i\) almost surely.

Fix such \((A,r)\) and let \(\theta,\bar\theta\) be minimisers. Lemma~\ref{lem:env} in the variable \(r_i\) gives \(\cos\theta_i=\cos\bar\theta_i\) for every \(i\), and in the variable \(A_b\) gives \(\sin x_b(\theta,A)=\sin x_b(\bar\theta,A)\) for every \(b\). A minimiser is a critical point of the smooth function \(H_{\mathrm F}(\cdot\,;A,r,h)\) on \(\Omega\):
\[
0=\partial_{\theta_i}H_{\mathrm F}=\sum_b\epsilon_{ib}\sin x_b(\theta,A)+hr_i\sin\theta_i ,
\]
where \(\epsilon_{ib}=1\) if \(i\) is the tail of \(b\), \(-1\) if \(i\) is its head, and \(0\) otherwise. The sum is the same for \(\theta\) and \(\bar\theta\), so \(hr_i\sin\theta_i=hr_i\sin\bar\theta_i\), and \(\sin\theta_i=\sin\bar\theta_i\) because \(hr_i>0\). With equal cosines, \(\theta_i=\bar\theta_i\) for every \(i\).
\end{proof}

\begin{lemma}[Zero-field ground states]\label{lem:U0}
Let \(d\ge1\) and \(L\ge3\). Let \(E_0(A)=\min_\theta H_0(\theta;A)\), and let \(G_0\subseteq\cA\) be the set of \(A\) at which all partial derivatives of \(E_0\) exist. Then \(G_0\) is Borel, \(\lambda(G_0)=1\), and \(G_0\) is invariant under \(\cG\). For every \(A\in G_0\) the minimisers of \(H_0(\cdot\,;A)\) form a single orbit \(\{\theta^\circ+\alpha\one:\alpha\in\T\}\).
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:Uh}, \(t\mapsto E_0(A+te_b)-t^2/2\) is concave for every \(b\), so Lemma~\ref{lem:ae} shows that \(G_0\) is Borel with \(\lambda(G_0)=1\). Since \(H_0(\chi\cdot\theta;\chi\cdot A)=H_0(\theta;A)\) and \(\theta\mapsto\chi\cdot\theta\) is a bijection of \(\Omega\), \(E_0(\chi\cdot A)=E_0(A)\); and \(A\mapsto\chi\cdot A\) is a translation. So the partial derivatives of \(E_0\) exist at \(\chi\cdot A\) if and only if they exist at \(A\), and \(G_0\) is \(\cG\)-invariant.

Fix \(A\in G_0\). By Lemma~\ref{lem:env} in each variable \(A_b\), every minimiser \(\theta\) has the same vector \((\sin x_b(\theta,A))_b=:(s_b)_b\), since \(\partial_{A_b}H_0=-\sin x_b\).

Let \(\theta,\theta'\) be minimisers, with \(x_b=x_b(\theta,A)\) and \(x'_b=x_b(\theta',A)\). Since \(\sin x'_b=\sin x_b\), either \(x'_b\equiv x_b\) or \(x'_b\equiv\pi-x_b\pmod{2\pi}\). Let \(S=\{b:x'_b\not\equiv x_b\}\). For \(b\in S\) we have \(\cos x_b\ne0\), since \(\cos x_b=0\) would give \(\pi-x_b\equiv x_b\); hence \(|s_b|<1\) on \(S\).

\emph{Domains.} Let \(V_1,\dots,V_m\) be the connected components of the graph \((\Lambda,\cE\setminus S)\), and \(\phi=\theta'-\theta\in\T^\Lambda\). For \(b=(i,j)\notin S\), \(0\equiv x'_b-x_b=\phi_i-\phi_j\), so \(\phi\) is constant on each \(V_q\), with value \(\phi_q\) say. Choose real lifts \(\hat\phi_q\) and put \(\hat\phi_i=\hat\phi_q\) for \(i\in V_q\).

\emph{Equal energy.} Bonds outside \(S\) contribute equally to \(H_0(\theta;A)\) and \(H_0(\theta';A)\), and \(\cos x'_b=-\cos x_b\) on \(S\). Hence \(0=H_0(\theta';A)-H_0(\theta;A)=2\sum_{b\in S}\cos x_b\).

\emph{Half-way rotation.} Let \(\theta^m=\theta+\hat\phi/2\), coordinatewise modulo \(2\pi\). For \(b\notin S\) both endpoints lie in one component, so \(x_b(\theta^m,A)=x_b\). For \(b=(i,j)\in S\), \(\hat\phi_i-\hat\phi_j\equiv\phi_i-\phi_j\equiv x'_b-x_b\equiv\pi-2x_b\pmod{2\pi}\). Fixing a real representative \(\hat x_b\) of \(x_b\), we get \(\hat\phi_i-\hat\phi_j=\pi-2\hat x_b+2\pi k_b\) with \(k_b\in\Z\), and so
\[
x_b(\theta^m,A)\equiv\hat x_b+\tfrac12(\hat\phi_i-\hat\phi_j)=\tfrac\pi2+\pi k_b,\qquad\cos x_b(\theta^m,A)=0,\qquad|\sin x_b(\theta^m,A)|=1 .
\]
Hence \(H_0(\theta^m;A)=-\sum_{b\notin S}\cos x_b=H_0(\theta;A)+\sum_{b\in S}\cos x_b=H_0(\theta;A)\), so \(\theta^m\) is also a minimiser, and therefore \(|\sin x_b(\theta^m,A)|=|s_b|<1\) for \(b\in S\). This contradicts \(|\sin x_b(\theta^m,A)|=1\) unless \(S=\emptyset\). If \(S=\emptyset\), then \(\phi\) is constant on the connected graph \((\Lambda,\cE)\), i.e.\ \(\theta'=\theta+\alpha\one\). Conversely, every \(\theta+\alpha\one\) is a minimiser.
\end{proof}

\begin{remark}
The proof uses only that the law of \(A\) is absolutely continuous on \(\T^\cE\), that the graph is finite and connected, and that the couplings have the form \(-J_b\cos x_b\) with \(J_b\ne0\); then \(J_b\sin x_b\) is the shared quantity and the energy identity reads \(\sum_{b\in S}J_b\cos x_b=0\). The argument does not vary one bond at a time; it uses the lattice structure, through the fact that two minimisers with the same bond sines differ by rigid rotations of domains.
\end{remark}

\begin{lemma}[Uniqueness with a Gaussian component]\label{lem:Ug}
Let \(s>0\). Let \((A,w)\in\cA\times(\R^2)^\Lambda\) be random with an arbitrary joint law, and let \(g=(g_i)\) be i.i.d.\ \(N(0,I_2)\), independent of \((A,w)\). Then almost surely \(H(\cdot\,;A,w+sg)\) has exactly one minimiser on \(\Omega\).
\end{lemma}

\begin{proof}
Let \(E(A,w,g)=\min_\theta H(\theta;A,w+sg)\), a continuous function. For fixed \((A,w)\) it is a minimum of affine functions of \(g\), with \(\partial_{g_{i,a}}H=-s\sigma_a(\theta_i)\) for \(a\in\{1,2\}\). Lemma~\ref{lem:ae} with \(X=\cA\times(\R^2)^\Lambda\), \(p=g\), \(c=0\) and \(\pi=N(0,I_{2N})\) shows that almost surely all partial derivatives of \(E\) in \(g\) exist. At such a point, Lemma~\ref{lem:env} in each variable \(g_{i,a}\) shows that all minimisers have the same \(s\sigma(\theta_i)\), hence, as \(s>0\), the same \(\theta_i\).
\end{proof}

\begin{remark}\label{rem:meas}
For \(H\) as in~\eqref{eq:H}, the set of disorders \((A,\eta)\) at which \(H(\cdot\,;A,\eta)\) has a unique minimiser is Borel: if the minimisers at \((A,\eta)\) lie in an open set \(U\subseteq\Omega\), then so do those at all nearby \((A',\eta')\), by compactness of \(\Omega\) and continuity of \(H\), so the diameter of the set of minimisers is upper semicontinuous in \((A,\eta)\). On this set the minimiser is a Borel function of the disorder: for continuous \(f\) on \(\Omega\), \(f\) evaluated at the minimiser equals \(\lim_{\beta\to\infty}\int f\dd\mu_\beta^{A,\eta}\) by Lemma~\ref{lem:laplace}(ii), and these integrals are continuous in \((A,\eta)\) by dominated convergence.
\end{remark}

\section{The gauge identity and the zero-temperature theorems}\label{sec:gauge}

\subsection{Gauge covariance and the kernel \texorpdfstring{\(\kappa_0\)}{kappa0}}

For \(\chi\in\cG\) and \(\eta\in(\R^2)^\Lambda\) put \((r_\chi\eta)_i=r_{\chi_i}\eta_i\). Since \(x_b(\chi\cdot\theta,\chi\cdot A)=x_b(\theta,A)\) and \(\eta_i\cdot\sigma(\theta_i)=(r_{\chi_i}\eta_i)\cdot\sigma(\theta_i+\chi_i)\), and since \(\nu\) is invariant under \(\theta\mapsto\chi\cdot\theta\),
\begin{equation}\label{eq:cov}
H(\chi\cdot\theta;\chi\cdot A,r_\chi\eta)=H(\theta;A,\eta),\qquad\mu_\beta^{\chi\cdot A,\,r_\chi\eta}=(\chi\cdot)_*\mu_\beta^{A,\eta}.
\end{equation}
The measure \(\lambda\) is \(\cG\)-invariant, because \(A\mapsto\chi\cdot A\) is a translation of the torus \(\cA\). Identifying \(\cG\) with \(\Omega\),
\begin{equation}\label{eq:QM}
Q(\chi\cdot\theta,\chi\cdot\theta')=Q(\theta,\theta'),\qquad Q(\theta'\cdot\tilde\theta,\theta')=M(\tilde\theta).
\end{equation}
By~\eqref{eq:cov} with \(\eta=0\), \(\mu'_{\beta_p}\) is gauge covariant for every \(\beta_p\in(0,\infty)\). With \(G_0\) as in Lemma~\ref{lem:U0}, define \(\kappa_0(A)=\Haar_{K(A)}\) for \(A\in G_0\), where \(K(A)\) is the orbit of minimisers of \(H_0(\cdot\,;A)\), and \(\kappa_0(A)=\nu\) for \(A\notin G_0\).

\begin{lemma}\label{lem:kappa0}
\(\kappa_0\) is a gauge-covariant probability kernel, and \(\mu'^{A}_{\beta_p}\Rightarrow\kappa_0(A)\) as \(\beta_p\to\infty\) for every \(A\in G_0\).
\end{lemma}

\begin{proof}
For \(A\in G_0\), \(H_0(\cdot\,;A)\) is invariant under global rotations and its minimisers form one orbit, so Lemma~\ref{lem:laplace}(iii) gives the convergence. For continuous \(f\) on \(\Omega\), \(A\mapsto\int f\dd\mu'^{A}_{\beta_p}\) is continuous, so \(A\mapsto\int f\dd\kappa_0(A)=\one_{G_0}(A)\lim_{\beta_p\to\infty}\int f\dd\mu'^{A}_{\beta_p}+\one_{G_0^c}(A)\int f\dd\nu\) is Borel, \(G_0\) being Borel; a monotone class argument extends this to bounded Borel \(f\). For covariance, \(G_0\) is \(\cG\)-invariant. For \(A\in G_0\), \(\kappa_0(\chi\cdot A)=\lim\mu'^{\chi\cdot A}_{\beta_p}=\lim(\chi\cdot)_*\mu'^{A}_{\beta_p}=(\chi\cdot)_*\kappa_0(A)\), because \((\chi\cdot)_*\) is weakly continuous. For \(A\notin G_0\), \(\kappa_0(\chi\cdot A)=\nu=(\chi\cdot)_*\nu\).
\end{proof}

\subsection{The gauge identity}

\begin{proposition}\label{prop:gauge}
Let \(\rho\) be a Borel probability measure on \(\R^2\), let \(\eta=(\eta_i)\) be i.i.d.\ with law \(\rho\), independent of \(A\sim\lambda\), and let \(\rho^\iso\) be the rotational average of \(\rho\). Let \(\kappa\) be gauge covariant, \(\psi\) bounded and measurable on the closed unit disk, and \(\beta\in(0,\infty)\). Then
\begin{equation}\label{eq:gauge}
\E_{A,\eta}\iint\psi(Q(\theta,\theta'))\,\mu_\beta^{A,\eta}(\dd\theta)\,\kappa(A;\dd\theta')
=\int P_\kappa(\dd B)\,\E_{\tilde\eta}\int\psi(M(\tilde\theta))\,\mu_\beta^{B,\tilde\eta}(\dd\tilde\theta),
\end{equation}
where \(\tilde\eta=(\tilde\eta_i)\) are i.i.d.\ with law \(\rho^\iso\), and \(P_\kappa\) is the law of \(B=(-\theta')\cdot A\), i.e.\ \(B_b=A_b-\theta'_i+\theta'_j\), when \(A\sim\lambda\) and, given \(A\), \(\theta'\sim\kappa(A)\).
\end{proposition}

\begin{proof}
\emph{Step 1 (uncorrelated frame to isotropic frame).} Let \(\phi\sim\nu\) be independent of \((A,\eta)\), and set \(A'=(-\phi)\cdot A\) and \(\eta'=r_{-\phi}\eta\). Given \(\phi\), \(A'\) is a translate of \(A\), so \(A'\sim\lambda\) and \(A'\) is independent of \((\phi,\eta)\). The coordinates \(\eta'_i=r_{-\phi_i}\eta_i\) are independent with law \(\rho^\iso\), because \(\phi_i\) is uniform and independent of \(\eta_i\). Hence \((A',\eta')\sim\lambda\otimes(\rho^\iso)^{\otimes\Lambda}\). By~\eqref{eq:cov} with \(\chi=\phi\), \(\mu_\beta^{A,\eta}=\mu_\beta^{\phi\cdot A',\,r_\phi\eta'}=(\phi\cdot)_*\mu_\beta^{A',\eta'}\); by covariance, \(\kappa(A)=(\phi\cdot)_*\kappa(A')\); and \(Q\) is invariant under the joint map~\eqref{eq:QM}. So the left side of~\eqref{eq:gauge} equals \(\E_{A',\eta'}\iint\psi(Q)\dd\mu_\beta^{A',\eta'}\dd\kappa(A')\). Covariance of \(\kappa\) is used only here.

\emph{Step 2 (isotropic frame to correlated frame).} Fix \((A',\theta')\) and put \(B=(-\theta')\cdot A'\). By~\eqref{eq:cov} with \(\chi=\theta'\), \(\mu_\beta^{A',\eta'}=(\theta'\cdot)_*\mu_\beta^{B,\,r_{-\theta'}\eta'}\), and \(Q(\theta'\cdot\tilde\theta,\theta')=M(\tilde\theta)\). So the integrand equals \(\Phi(B,r_{-\theta'}\eta')\), where \(\Phi(B,\eta):=\int\psi(M)\dd\mu_\beta^{B,\eta}\) is jointly measurable. Realize \(\theta'\) with conditional law \(\kappa(A')\) given \((A',\eta')\); then \(\eta'\) is independent of \((A',\theta')\). For fixed \(\theta'\), \(r_{-\theta'}\eta'\) has the law of \(\eta'\), by isotropy of \(\rho^\iso\) and the product structure. By Fubini's theorem the expression equals \(\E_{A'}\int\kappa(A';\dd\theta')\,\E_{\tilde\eta}\Phi((-\theta')\cdot A',\tilde\eta)=\int P_\kappa(\dd B)\,\E_{\tilde\eta}\Phi(B,\tilde\eta)\).
\end{proof}

\begin{remark}[Consistency with OON's identity (43)]\label{rem:43}
Let \(\rho\) be the law of \(hre_1\) with \(r\) Rayleigh, so that \(\rho^\iso=N(0,h^2I_2)\) and \(\tilde\eta\) has the law of \(h\eta\) with \(\eta\) standard Gaussian. Let \(\kappa=\mu'_{\beta_p}\). For fixed \(\theta'\), the map \(A\mapsto(-\theta')\cdot A\) preserves \(\lambda\); moreover \(\cos x_b(\theta',A)=\cos B_b\), and \(Z_0\) is gauge invariant. Hence, for bounded measurable \(F\) on \(\cA\),
\[
\int F\dd P_\kappa=\int\nu(\dd\theta')\int\lambda(\dd A)\,\frac{e^{\beta_p\sum_b\cos x_b(\theta',A)}}{Z_0(A;\beta_p)}F((-\theta')\cdot A)=\int\lambda(\dd B)\,w_{\beta_p}(B)\,F(B),
\]
i.e.\ \(P_{\mu'_{\beta_p}}=P^{(\beta_p)}_\corr\). Then~\eqref{eq:gauge} is~\eqref{eq:43}, the equality of the first and last members of OON's (43). It also matches OON's remark that the correlated bonds can be sampled as \(B_{ij}=A_{ij}-\theta_i+\theta_j\) from an equilibrium configuration \(\theta\) of the zero-field model, a method they attribute to Oshima, Arai and Hukushima~\cite{oah}; see~\cite[p.~8]{oon}.
\end{remark}

\subsection{Proofs of Theorems~\ref{thm:A}--\ref{thm:Bp} and Proposition~\ref{prop:D}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part (a) is Lemma~\ref{lem:Uh}; let \(G_h\) be the corresponding full-measure set. Fix \(L\) and \(\beta_p\). For \((A,r)\in G_h\), the function \(g_A(\theta):=\int|Q(\theta,\theta')|^2\mu'^{A}_{\beta_p}(\dd\theta')\) is continuous on \(\Omega\), and \(\mu^{A,r}_{\beta,h}\Rightarrow\delta_{\theta^h}\) as \(\beta\to\infty\) by Lemma~\ref{lem:laplace}(ii). Hence the integrand of \(a_L(\beta,\beta_p)\), namely \(\int g_A\dd\mu^{A,r}_{\beta,h}\), converges to \(g_A(\theta^h)\). It takes values in \([0,1]\), so bounded convergence over \((A,r)\) and Lemma~\ref{lem:L1} give
\[
\EF\,g_A(\theta^h)=\lim_{\beta\to\infty}a_L(\beta,\beta_p)\le\eps_L(d,h).
\]
The temperature limit is taken at fixed \(L\), on the uncorrelated side, whose disorder law does not depend on \(\beta\) or \(\beta_p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Bp}]
Let \(\beta<\infty\), and apply Proposition~\ref{prop:gauge} with \(\rho\) the law of \(hre_1\) and \(\psi(q)=|q|^2\). As in Remark~\ref{rem:43}, the right side of~\eqref{eq:gauge} is \(\int P_\kappa(\dd B)\,\E_\eta\int|M|^2\dd\mu_\beta^{B,h\eta}\), which is at most \(\eps_L(d,h)\) because Theorem~\ref{thm:oon} bounds the inner average for every \(B\). For \(\beta=\infty\), let \((A,r)\in G_h\). The function \(\theta\mapsto\int|Q(\theta,\theta')|^2\kappa(A;\dd\theta')\) is continuous with values in \([0,1]\), and \(\mu^{A,r}_{\beta,h}\Rightarrow\delta_{\theta^h}\); bounded convergence over \((A,r)\), exactly as in the proof of Theorem~\ref{thm:A}, gives the bound at \(\beta=\infty\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The orbit statement is Lemma~\ref{lem:U0}. For \(A\in G_0\) and every \(\theta\),
\[
\int|Q(\theta,\theta')|^2\kappa_0(A;\dd\theta')=\frac1{2\pi}\int_0^{2\pi}|e^{-i\alpha}Q(\theta,\theta^0)|^2\dd\alpha=|Q(\theta,\theta^0)|^2 .
\]
Theorem~\ref{thm:Bp} with \(\kappa=\kappa_0\) (Lemma~\ref{lem:kappa0}) and \(\beta=\infty\) gives the bound, since \(\lambda(G_0)=1\). Alternatively, by Lemma~\ref{lem:kappa0}, for \((A,r)\in G_h\) with \(A\in G_0\) the integrand of Theorem~\ref{thm:A} converges to \(|Q(\theta^h,\theta^0)|^2\) as \(\beta_p\to\infty\), and bounded convergence applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:D}]
Let \(F\) be bounded and continuous on \(\cA\). By Remark~\ref{rem:43}, \(\int F\dd P^{(\beta_p)}_\corr=\E_A\int F((-\theta')\cdot A)\,\mu'^{A}_{\beta_p}(\dd\theta')\). For \(A\in G_0\), the integrand is continuous in \(\theta'\), and \(\mu'^{A}_{\beta_p}\Rightarrow\kappa_0(A)\) (Lemma~\ref{lem:kappa0}). Since constants act trivially on bonds, \((-(\theta^0+\alpha\one))\cdot A=(-\theta^0)\cdot A\), so \(\int F((-\theta')\cdot A)\,\kappa_0(A;\dd\theta')=F((-\theta^0(A))\cdot A)\). Bounded convergence gives \(\int F\dd P^{(\beta_p)}_\corr\to\E_A F((-\theta^0(A))\cdot A)\), and the limit law is \(P^{(\infty)}_\corr=P_{\kappa_0}\). Now let \(d\le4\), \(h>0\), \(\beta<\infty\). Proposition~\ref{prop:gauge} with \(\kappa=\kappa_0\), \(\rho\) the law of \(hre_1\) and \(\psi=|\cdot|^2\) identifies \(\int P^{(\infty)}_\corr(\dd B)\,\E_\eta\int|M|^2\dd\mu_\beta^{B,h\eta}\) with the left side of Theorem~\ref{thm:Bp} for \(\kappa=\kappa_0\), and Theorem~\ref{thm:oon} bounds it by \(\eps_L(d,h)\). The passage to \(\beta=\infty\) is the second half of the proof of Theorem~\ref{thm:Bp}; the uncorrelated-side limit cannot be skipped, since~\eqref{eq:gauge} and Theorem~\ref{thm:oon} are statements at finite \(\beta\).
\end{proof}

\section{Fields with a Gaussian component}\label{sec:noisy}

\subsection{The correlated-frame bound}

\begin{theorem}\label{thm:corrframe}
Let \(d\le4\) and \(s>0\). Let \(w=(w_i)\) be i.i.d.\ random vectors in \(\R^2\) whose law is invariant under rotations, and let \(g=(g_i)\) be i.i.d.\ \(N(0,I_2)\), independent of \(w\). Then for every \(B\in\cA\) and every \(\beta\in(0,\infty)\),
\[
\E_{g,w}\int|M|^2\dd\mu_\beta^{B,\,sg+w}\le\eps_L(d,s),
\]
with \(\eps_L(d,s)\) as in Theorem~\ref{thm:C}. The bound depends neither on the law of \(w\) nor on \(\beta\) or \(B\).
\end{theorem}

For \(w=0\) this is Theorem~\ref{thm:oon} with \(h=s\).

\begin{proof}
Write \(w_i=R_i\omega_i\) with \(R_i=|w_i|\), where \(\omega_i=w_i/R_i\) if \(R_i>0\), and \(\omega_i\) is an independent uniform point of the unit circle if \(R_i=0\). Rotation invariance gives that \(\omega_i\) is uniform and independent of \(R_i\): if \(\alpha\) is uniform and independent of \(w_i\), then \(r_\alpha w_i\) has the law of \(w_i\), while \((|r_\alpha w_i|,r_\alpha\omega_i)=(R_i,r_\alpha\omega_i)\) has independent coordinates with the second uniform. Hence \(R=(R_i)\), \(\omega=(\omega_i)\) and \(g\) are independent, \(\omega\) and \(g\) have i.i.d.\ coordinates, and \(\omega_i\) is uniform.

Condition on \(R\). At fixed \((B,R)\), the field is \(sg_i+R_i\omega_i\), and the pair \((g,\omega)\) plays the role of OON's random field: OON's \(\E_\eta\) becomes \(\E_{g,\omega}\), and OON's \(h\eta_i\) becomes \(sg_i+R_i\omega_i\). The box averages of OON's Eq.~(A4) are taken of \(g\) only, \(\hat g_{\Lambda',a}=|\Lambda'|^{-1}\sum_{i\in\Lambda'}g_{i,a}\). Appendix~\ref{app:table} goes through OON's Appendix~A step by step with these substitutions. Every constant has its OON value with \(h\) replaced by \(s\), and none depends on \(R\), \(\beta\) or \(B\). Hence \(\E_{g,\omega}\int|M|^2\dd\mu_\beta^{B,sg+R\omega}\le\eps_L(d,s)\) for every \(R\), and averaging over \(R\) proves the theorem. Because the bound is uniform in \(R\), no moment assumption on \(w\) is needed.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:C} and~\ref{thm:Cp}}

\begin{proof}[Proof of Theorem~\ref{thm:Cp}]
Since \(N(0,s^2I_2)\) is isotropic, \((r_\alpha)_*(\rho_1*N(0,s^2I_2))=(r_\alpha)_*\rho_1*N(0,s^2I_2)\); averaging over \(\alpha\) gives \(\rho^\iso=\rho_1^\iso*N(0,s^2I_2)\), with \(\rho_1^\iso\) isotropic. So \(\tilde\eta_i\sim\rho^\iso\) can be realized as \(\tilde\eta_i=w_i+sg_i\) with \(w_i\sim\rho_1^\iso\) and \(g_i\sim N(0,I_2)\) independent, i.i.d.\ over \(i\).

(i) By Proposition~\ref{prop:gauge} with \(\psi=|\cdot|^2\), the left side equals \(\int P_\kappa(\dd B)\,\E_{g,w}\int|M|^2\dd\mu_\beta^{B,sg+w}\), which is at most \(\eps_L(d,s)\) by Theorem~\ref{thm:corrframe} applied for each \(B\). The kernels \(\mu'_{\beta_p}\) and \(\kappa_0\) are gauge covariant by~\eqref{eq:cov} and Lemma~\ref{lem:kappa0}.

(ii) Let \(G\) be the set on which \(H(\cdot\,;A,\eta)\) has a unique minimiser \(\theta^{A,\eta}\). By Remark~\ref{rem:meas}, \(G\) is Borel and \(\theta^{A,\eta}\) is a Borel function on \(G\); by assumption \(G\) has full measure. For \((A,\eta)\in G\), \(\mu_\beta^{A,\eta}\Rightarrow\delta_{\theta^{A,\eta}}\) by Lemma~\ref{lem:laplace}(ii), and \(\theta\mapsto\int|Q(\theta,\theta')|^2\kappa(A;\dd\theta')\) is continuous with values in \([0,1]\). Bounded convergence over \((A,\eta)\) carries the bound of (i) to \(\beta=\infty\). For \(\rho=\rho_0*N(0,s^2I_2)\), write \(\eta_i=w_i+sg_i\) with \(w_i\sim\rho_0\) independent of \(g\); Lemma~\ref{lem:Ug} gives uniqueness. For OON's law, Lemma~\ref{lem:Uh} does.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Here \(\rho=\delta_{he}*N(0,s^2I_2)\), so the hypothesis of Theorem~\ref{thm:Cp} holds with \(\rho_1=\delta_{he}\), and part (ii) applies by Lemma~\ref{lem:Ug} with \(w_i=he\). Theorem~\ref{thm:Cp} with \(\kappa=\mu'_{\beta_p}\) for \(\beta_p<\infty\) and \(\kappa=\kappa_0\) for \(\beta_p=\infty\) gives all four combinations of finite and infinite \(\beta\), \(\beta_p\). The sequence \(\eps_L(d,s)\) does not involve \(h\) or \(e\).
\end{proof}

\subsection{Where \texorpdfstring{\(s>0\)}{s>0} is used}

The noise strength \(s\) enters at exactly three places.
\begin{enumerate}[(1)]
\item OON's Eqs.~(A19)--(A20) and (A16): the Gaussian integration by parts on the box average \(\hat g\) converts the odd free-energy difference into the box magnetization through \(\partial f/\partial\hat g_{\Lambda,a}=-(s|\Lambda|/|\Lambda_0|)\,m\). Dividing by \(s\) gives the factor \(1/s\) in (A16), which propagates to the constants of (A22)--(A27) and to \(\eps_L\) for \(d\le3\).
\item OON's Eqs.~(A28)--(A30), for \(d=4\): \(\Phi'=-(s\ell^4/|\Lambda_0|)\,m\) and \(K_4=(K_1+K_2)/(2s)\), which fix \(p_\delta\), \(t_\delta\) and hence the constants in (A37)--(A38).
\item Lemma~\ref{lem:Ug}, for a first replica at zero temperature: \(\partial H/\partial g_i=-s\sigma(\theta_i)\) must not vanish.
\end{enumerate}
No other step depends on \(s\), and no step depends on \(h\) or on the radii \(R_i\): the spin-wave bound of OON's Section~A2, the covering combinatorics, the reversal symmetry and Section~A6 are free of both. The isotropic part \(w_i\) is rotated with the spins at no cost and is never differentiated or integrated by parts.

\section{What is not claimed}\label{sec:scope}

\begin{itemize}[leftmargin=1.5em]
\item \emph{Mode of convergence.} The bounds concern the disorder average of \(|Q|^2\) at each \(L\). Almost-sure vanishing of the overlap as \(L\to\infty\) is not claimed, as in~\cite[p.~6]{oon}.
\item \emph{Two nonzero fields.} Both replicas in nonzero fields are not covered, for the reason OON give~\cite[pp.~7--8]{oon}: the gauge transformation then correlates the field with the bonds.
\item \emph{Strictly uniform field.} The case \(s=0\), in particular the strictly uniform field~\cite[Eq.~(46), p.~8]{oon}, is not covered. It is exactly where items (1) and (2) of the list above fail: without a Gaussian component there is no variable to integrate by parts. OON discuss this case and fields of fixed magnitude~\cite[p.~8]{oon}.
\item \emph{Boundary conditions and dimension.} Only the torus is considered. Nothing is claimed for \(d\ge5\).
\item \emph{Four dimensions.} For \(d=4\) all results inherit the condensed form of OON's four-dimensional multiscale step (Remark~\ref{rem:main}(b)).
\end{itemize}

\appendix
\section{The proof of OON's Theorem~1 with the field \texorpdfstring{\(sg_i+R_i\omega_i\)}{s g + R omega}}\label{app:table}

The table goes through OON's Appendix~A~\cite[pp.~9--14]{oon} with the substitutions of the proof of Theorem~\ref{thm:corrframe}: the random field is the pair \((g,\omega)\) at fixed \((B,R)\), OON's \(h\eta_i\) is replaced by \(sg_i+R_i\omega_i\), and box averages are taken of \(g\) only. OON's auxiliary uniform field \(u\) is kept. To avoid a clash with the noise strength, the step size that OON call \(s\) in their Section~A4(d) is called \(t_*\) here. Section numbers and equation numbers are OON's.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}}
\toprule
OON step & Change & Why it holds\\
\midrule
\endhead
\bottomrule
\endfoot
A1, (A1)--(A3): Hamiltonian, boundary conditions, free energy \(f\), box magnetization & field \(sg_i+R_i\omega_i+u\) & definitions\\
A1, (A4): box average Gaussian with variance \(1/|\Lambda|\), independent of the other field variables & taken of \(g\) only & Gaussian property of \(g\); \(\omega\) is independent of \(g\)\\
(P1), (A5): \(\partial f/\partial\hat g_{\Lambda,a}=-(s|\Lambda|/|\Lambda_0|)\,m^\tau_{\Lambda,a}\), \(\partial f/\partial u_a=-m^\tau_{\Lambda_0,a}\); \(f\) concave & \(h\to s\); concavity in \((g,u)\) & \(g\) and \(u\) enter the Hamiltonian linearly; concavity in \(\omega\) is never used\\
(P2), (A6): \(|f^\tau-f^{\tau'}|\le K_3/\ell\) & none & field-free\\
(P3), (A7): rotation by \(\pi\) maps \((g,\omega,u,\tau)\) to \((-g,-\omega,-u,\tau+\pi)\) & include \(\omega\) & the law of \((g,\omega)\) is invariant under a global sign change\\
(P4), (A8): DLR property & none & nearest-neighbour interactions\\
A2, (A9)--(A15): spin waves \(R_\pm\); \(K_1=d2^{d+3}\pi^2\), \(K_2=2^{d+2}\) & \(R_\pm\) also rotates \(\omega_i\) & \((r_\alpha(sg_i+R_i\omega_i))\cdot(r_\alpha\sigma_i)\) is unchanged, so the cost is OON's. In the annulus, \((r_{\pm\alpha_i}g_i,r_{\pm\alpha_i}\omega_i)\) has the law of \((g_i,\omega_i)\) and is independent of the conditioning; inside \(\Lambda\), \(r_{\pm\pi}\) reverses both. So (A9) holds with the field reversed to \((-g,-\omega)\) on \(\Lambda\)\\
A3, (A16)--(A18): \(\Phi(t)=\E[f\mid\hat g=t]\), \(G(t)=\Phi(-t)-\Phi(t)\), \(|G|\le\epsilon\) & none & given \(\hat g=t\), the remaining variables (\(g^\perp\) and \(\omega\) on \(\Lambda\), the rest) are independent of \(\hat g\), and their law is invariant under reversal on \(\Lambda\)\\
(A19): \(G'(t)=(s\ell^d/|\Lambda_0|)[m(t)+m(-t)]\) & \(s\) enters & (A5)\\
(A20) and the integration by parts; (A16) with denominator \(2\sqrt{2\pi}\,s\) & division by \(s\) & \(\hat g\sim N(0,\ell^{-d})\) is symmetric\\
A4(a): comparison with periodic boundary conditions & none & (A6)\\
A4(b), (A23): partition of the torus & constants from (A16) & (A16) with \(\Lambda_0\) the torus; the boundary condition does not depend on the field\\
A4(c), (A24): integration over \(u\) & none & (A5); bounded derivatives\\
A4(d), (A25): convexity in \(u\) at the field-dependent maximiser \(\tau^*(g,\omega)\); \(t_*=\ell^{-4/(8-d)}\); \(\E[Y_a]=-\E[X_a]\) & none & \(-f\) is concave in \(u\) for a fixed field; reversal (P3) and the symmetric law\\
A4(e), (A26)--(A27): fluctuations & none & the \(X_a(\Lambda_j)\) depend on \((g,\omega)\) in disjoint boxes, so they are independent; values in \([-1,1]\)\\
A5, (A28)--(A31): good boxes; \(\Phi(t)=\E[f\mid\hat g=t,(g,\omega)_{\mathrm{out}}]\) concave, so \(m\) is nondecreasing & \(\Phi'=-(s\ell^4/|\Lambda_0|)\,m\); \(K_4=(K_1+K_2)/(2s)\), hence \(p_\delta\), \(t_\delta\) & \(f\) is concave in \(g\); \(\hat g\) is independent of \(g^\perp\), \(\omega\) and the annulus\\
A5(\(\alpha\)), (A32)--(A33): uncovered sites & none & the \(Z_l\), \(S_l\) are box averages of \(g\) only\\
A5(\(\beta\)), (A34)--(A36): good boxes in the covering & condition on \((g,\omega)\) outside \(2D\) & \(E_D\in\sigma(\hat g_D,g_{\mathrm{out}})\subseteq\sigma(\hat g_D,(g,\omega)_{\mathrm{out}})\), and (A28) holds for every value of the outside field\\
A5, general sizes and uniformity in the boundary condition, (A37)--(A38) & constants depend on \((d,s)\) & as in OON\\
A6, (A39)--(A42): second moment from box magnetizations & none & deterministic DLR bound (A41), then (A22) or (A38) for each box with an arbitrary boundary condition\\
\end{longtable}
}

Every constant has OON's value with \(h\) replaced by \(s\); none depends on \(R\) (in particular not on \(h\) in Theorem~\ref{thm:C}), on \(\beta\) or on \(B\). For \(d=4\), the rows for Section~A5 re-run steps that OON give in condensed form (Remark~\ref{rem:main}(b)).

\begingroup
\raggedright

\endgroup
\end{document}